\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,booktabs,microtype}
\usepackage[letterpaper,left=1in,right=1in,top=0.76in,bottom=0.78in]{geometry}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={State counting across a weak kinetic cut in dipole-conserving matter},pdfauthor={Mark Gladden - Astra 6.2}}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\rel}{\mathrm{rel}}
\newcommand{\full}{\mathrm{full}}
\newcommand{\dd}{\mathrm d}
\newcommand{\Dij}{D_{ij}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Ncal}{\mathcal N}
\newcommand{\cQ}{\mathcal Q}
\allowdisplaybreaks[2]
\title{State counting across a weak kinetic cut in dipole-conserving matter}
\author{Mark Gladden - Astra 6.2\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Strictly positive pair inertia gives a finite fixed-dipole heat trace in each bounded box. At fixed particle density, however, a particle far from a localized cloud can carry enough low-energy relative states to drive the free energy per particle to minus infinity. We prove this for both bosons and fermions when the kinetic coefficients share a stretched-exponential upper bound with exponent greater than spatial dimension. The result allows nonnegative differential terms of fixed order and arity. For a small ordinary kinetic floor, a construction with many simultaneous cuts gives a divergent lower bound on the logarithm of the full partition function per volume as the floor vanishes, with the tiled thermodynamic limit taken first. A nonlocal dipole-preserving floor gives the same lower bound on the relative fiber. We also treat a logarithmic enhancement of the critical tail and construct classical kernels with the same finite moment data but different thermodynamic behavior. The bounds give neither a converse nor a matching weak-floor asymptotic.
\end{abstract}

\section{One particle across a cut}
Consider bosons on a line with pair kinetic energy proportional to their squared momentum difference. Let the proportionality factor at separation \(r\) be \(K(r)=e^{-r^2}\). At any fixed system size every pair is coupled. Yet the pair coefficient across a gap proportional to \(L\) is exponentially small in \(L^2\). A fixed energy budget can therefore allow exponentially many oscillations of a relative coordinate. Can this degree of freedom be counted in the actual quantum Hilbert space? A pointwise small kinetic eigenvalue is not sufficient. One must localize the other particles, keep the dipole fixed, respect particle statistics, and produce a whole space of states with a uniform energy bound.

For this example, with zero potential and at an admissible fixed density, we find at least \(\exp(cL^2-O(\log L))\) relative states below \(C N+C\). Here and below a count below an energy means the dimension of the corresponding spectral subspace, with the endpoint included. The cost of packing \(N-1\) localized particles is only \(O(N)\). The count defeats their Boltzmann penalty at \emph{every} fixed inverse temperature \(\beta>0\). For the same Gaussian, the positive term in this single-cut bound is only of volume order in two dimensions and subvolume order in three. The one-dimensional example neither classifies Gaussian tails in higher dimensions nor requires a change of spectral type in any individual box.

Two questions motivate the general result. Can a positive interaction of higher but fixed differential order remove the large state count? Does adding ordinary kinetic energy bound the log partition function per unit volume uniformly as the added coefficient tends to zero? For the class specified below, the answer to both questions is negative when the tail is sufficiently fast. For the first we use a single relative coordinate and a uniform cloud localization estimate. For the second we repeat this construction in many cells. Each cell must have a movable center, and differentiation across cells must be paid for. Treating the cells as independent subsystems would omit precisely these issues. Figure~\ref{fig:cuts} shows how the two trial spaces are arranged.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/weak-cuts.pdf}
\caption{Trial supports, shown schematically in one dimension. In A, only one small packet in the isolated particle's fixed-width interval is occupied in each trial state; the cloud translates to keep the total dipole fixed. In B, the choice is repeated in each macrocell. The center coordinate of each cell is localized rather than fixed to a point. The dashed arc illustrates an interaction across a boundary, not a term removed from the Hamiltonian. Site counts and packet widths are illustrative.}
\label{fig:cuts}
\end{figure}

\newpage
\paragraph{Relation to earlier work.}
Sadki, Prakash and Sondhi quantized continuum momentum-difference interactions, including variants of higher momentum degree, and analyzed few-body spectra and the role of the edge of a compactly supported pair inertia \cite{few}. Their classical statistical mechanics on a line \cite[Sec.~III]{classical} uses the determinant of an interaction-graph Laplacian after Gaussian momentum integration. For a pair kernel bounded on both sides by constant multiples of an exponential with the same decay rate, their free energy per particle stays bounded. This is neither a quantum upper bound nor a thermodynamic-limit existence theorem. The obstruction here requires no exact disconnected component. It also differs from the infinite Gibbs trace of a free momentum-independent energy \cite[Sec.~6]{carroll}. Field theories with a large number of components and an interaction-induced momentum-dependent self-energy \cite{large} do not reduce by assumption to our fixed-particle canonical operators.

\section{Relative and full forms}\label{sec:model}
For \(N\ge2\), let \(\Lambda_L=(-L/2,L/2)^d\), \(D(x)=\sum_{i=1}^N x_i\), and
\[
 \Omega_{N,L}=\Lambda_L^N\cap\{D(x)=0\}.
\]
Use Euclidean volume on the box or induced Euclidean measure on the plane, and set \(\hbar=k_B=1\). The operators \(\Dij=\nabla_i-\nabla_j\) are tangent to this plane. On it, a component of \(\Dij\) means differentiation along the corresponding vector \(e_i-e_j\) of particle indices. On the full space these derivatives also annihilate any smooth function of \(D\). Thus the fixed-\(D\) operator counts only relative motion. It does not restrict the position and momentum of the center of mass simultaneously. Without an ordinary momentum floor the full form has no derivative in this common center direction.

The basic closed Dirichlet form is obtained from
\begin{equation}\label{eq:quadratic}
 \cQ_{2,\mathrm{kin}}[\psi]
 =\frac12\sum_{i<j}\int K(|x_i-x_j|)\,|\Dij\psi|^2 .
\end{equation}
We require \(K\) bounded, continuous and strictly positive. The general form we treat is
\begin{equation}\label{eq:form}
 \cQ_N[\psi]=\cQ_{2,\mathrm{kin}}[\psi]
 +\sum_{I,\nu}\int a_{I,\nu}(x_I)\,|P_{I,\nu}(\nabla)\psi|^2
 +\int U_N|\psi|^2 .
\end{equation}
\begin{itemize}
\item The fixed integers \(r\ge2\), \(s\ge1\) bound \(|I|\) and the degree of \(P_{I,\nu}\), respectively. The sets \(I\) have at least two members. The operators are obtained from a fixed finite family of constant-coefficient polynomials in components of \(\Dij\) for \(i,j\in I\), by relabeling. In particular there are boundedly many terms per subset and their coefficients have bounds independent of \(N,L\). The sum of squared norms, not a formal symbol quantized by some other ordering, defines the interaction.
\item The kinetic coefficients are translation invariant, with measurable nonnegative \(a_{I,\nu}\), and the whole form is permutation invariant. A common positive bounded nonincreasing function \(A\) satisfies
\[
 K(t)\le A(t),\qquad a_{I,\nu}(x_I)\le A(\diam\{x_i:i\in I\}).
\]
For the main example \(A(t)\le C e^{-\kappa t^\alpha}\) at large \(t\). For other tails we require the packing summability condition
\begin{equation}\label{eq:packing}
 \int_1^\infty t^{d(r-1)-1}A((t-C_0)_+)\,\dd t<\infty .
\end{equation}
Here \(C_0\) bounds the fixed error in estimating diameters from cloud centers. Fixed shifts leave this integrability unchanged. Bounds on the pair part and all higher terms must hold for the \emph{same} envelope.
\item \(U_N\ge -BN\) globally, and \(U_N\le uN\) on the supports used in the result at hand, with constants independent of size. For the result being applied, this upper bound is required throughout its assigned support region, including its permutation images. The single-cloud and tiled assumptions are distinct. In the tiled case the same constants must work for all cell counts and all sufficiently large admissible cell sizes used below. The potential bounds hold for \(U_N=0\); hard cores must leave the supports in their allowed interior. A bounded finite-range pair potential costs \(O(N)\) there because each particle has boundedly many neighbors in range.
\item We assume the Dirichlet forms used below are densely defined, semibounded and closable, and their form domains contain the indicated smooth trial functions. We use their Friedrichs realizations; measurability of the higher-order coefficients alone is not a closability criterion.
\end{itemize}
For each of the two statistics denote the heat trace by \(Z_{\pm}^{\rel}\) on \(L^2(\Omega_{N,L})\) and by \(Z_{\pm}^{\full}\) on \(L^2(\Lambda_L^N)\) when a full-space floor is present. Here \(+\) denotes symmetric states and \(-\) antisymmetric states; \(Z(\beta)=\Tr e^{-\beta H}\) is taken within that sector. No classical factorial is applied to either trace.

\begin{lem}[Finite-box relative trace]\label{lem:finite}
For each fixed \(N,L\), the relative realization of \eqref{eq:form} has compact resolvent and \(Z_\pm^\rel(\beta)<\infty\) for \(\beta>0\).
\end{lem}
\begin{proof}
Let \(k_L=\min_{0\le t\le\sqrt d L}K(t)>0\). A tangent gradient has \(\sum_i g_i=0\), and expansion of squares gives
\[
 \sum_{i<j}|g_i-g_j|^2=N\sum_i|g_i|^2-\Big|\sum_i g_i\Big|^2.
\]
Consequently \(\cQ_N+BN\|\cdot\|^2\) dominates \((Nk_L/2)\|\nabla_{\rel}\cdot\|^2\) on the Dirichlet domain. The relative polytope embeds in a bounded Euclidean cube of dimension \(d(N-1)\); zero extension, followed by eigenvalue comparison with its Dirichlet Laplacian, gives compactness and heat-trace summability. Restricting to a symmetry sector cannot increase the count. No uniform lower bound on \(k_L\) is asserted.
\end{proof}

\section{A single cut and finite derivative order}
Choose a fixed density \(\rho>0\) permitting the uniformly separated cloud packing below, and let \(L=(N/\rho)^{1/d}\). For vanishing potential the spacing may be chosen to accommodate any fixed finite density; with a prescribed exclusion distance a sufficiently small fixed density suffices. Constants in what follows may depend on that spacing, the model, and \(d,r,s,\rho\), but not on volume. Put \(h(R)=\log(1/A(R))\).

\begin{thm}[Count on the relative fiber]\label{thm:one}
Under \eqref{eq:form} and \eqref{eq:packing}, take \(c=1/5\) and assume the single-cloud potential and domain conditions above. There are \(C_1,C_2,C_3>0\) and, for each \(\beta>0\), a \(C_\beta>0\) such that, for large \(N\) with \(N^{r-1}A(cL)\) sufficiently small, both symmetry sectors satisfy
\begin{align}
 \log\Ncal_\pm^\rel(C_1 N+C_2)
 &\ge \frac{d}{2s}\{h(cL)-(r-1)\log N\}-C_3, \label{eq:count}\\
 \log Z_\pm^\rel(\beta)
 &\ge \frac{d}{2s}\{h(cL)-(r-1)\log N\}-C_\beta N-C_\beta .
 \label{eq:one}
\end{align}
In particular, \(h(R)\ge \kappa R^\alpha-O(1)\) with \(\alpha>d\) implies that \(F_\pm^\rel/N=-(\beta N)^{-1}\log Z_\pm^\rel\) tends to minus infinity at each fixed \(\beta>0\).
\end{thm}

The proof has two separate uniformity requirements. The physical width of each cloud particle must stay bounded as the cloud grows. At the same time, a derivative involving boundedly many particle indices must have bounded cost on the cloud packet.

\begin{lem}[A localized cloud at prescribed mean]\label{lem:cloud}
For each \(M\ge2\) there is a real \(M\times(M-1)\) matrix \(V\) with orthonormal columns spanning \(\mathbf 1^\perp\) and
\begin{equation}\label{eq:row}
 \sup_j\sum_\ell |V_{j\ell}|\le C_H=\frac{\sqrt2}{1-\sqrt{2/3}}.
\end{equation}
For a product \(\Phi(u)\) of identical, real, normalized smooth compactly supported one-dimensional functions of fixed width, every product of \(k\le s\) directional derivatives with constant real coefficient vectors \(w_i\) satisfies
\[
 \left\|\prod_{i=1}^k (w_i\cdot\nabla_u)\Phi\right\|_2
 \le C_k\prod_{i=1}^k\|w_i\|_2 ,
\]
uniformly in the number of factors of the packet.
\end{lem}
\begin{proof}
Split a set of \(n\) leaves into \(n_1=\lfloor n/2\rfloor\), \(n_2=\lceil n/2\rceil\). Its wavelet is constant \(+\sqrt{n_2/(n_1n)}\) on the first child and \(-\sqrt{n_1/(n_2n)}\) on the second, and zero elsewhere. Recurse until every leaf is a singleton. Zero mean, normalization and orthogonality follow from disjointness or nesting of the supports. There are \(M-1\) internal nodes. Along a leaf-to-root path the ancestor size increases at least geometrically, with child size at most \(2n/3\). Each entry in the row is bounded by \(\sqrt{2/n}\), and summing gives \eqref{eq:row}. For powers of two the sharper bound is \(\sum_{\ell\ge1}2^{-\ell/2}=1+\sqrt2\).

By Plancherel the product momentum density is the joint law of independent coordinates \(\xi_a\) with common density \(|\widehat\eta|^2\), using a unitary transform. Reality gives a symmetric law with all moments finite. In the expansion of \(\mathbb E|\sum_a w_a\xi_a|^{2k}\) only even multiplicities remain. After factoring out a constant depending only on the first \(2k\) moments and \(k\), the sum of the monomials in \(w_a^2\) is bounded by \((\sum_a w_a^2)^k\), by the multinomial formula. For mixed directions apply H\"older with \(k\) equal exponents to \(\mathbb E\prod_i |w_i\cdot\xi|^2\). This proves the derivative bound.
\end{proof}

\paragraph{Geometry.}
Take \(M=N-1\). Center the \(M\) cloud sites \(a_j\) in a cube of side \(L/4\) about the origin with \(\sum_j a_j=0\) and a fixed minimum spacing \(a>0\). For instance, select opposite pairs of sites on a symmetric fixed-spacing grid, with the origin included if \(M\) is odd. The grid can be chosen to have enough sites for all large \(N\) at the stated density. Put the first particle coordinate \(y\) in a cube \(I_L\) of fixed side \(\ell\), centered at \(-3Le_1/8\). In each Cartesian direction write
\begin{equation}\label{eq:onecoords}
 x_1=y,\qquad x_{j+1}=a_j+(Vu)_j-y/M,\quad 1\le j\le M .
\end{equation}
These coordinates have a constant nonzero Euclidean Jacobian, absorbed in normalization. Take \(u_{\ell,\mu}\) in a fixed small interval about zero. By \eqref{eq:row} its physical contribution is bounded by \(w<a/10\) in each component, which we take still smaller if needed. The small variation of \(y/M\) does not compromise disjointness of the individual particle cells. The translation of their centers by the central value of \(-y/M\) is \(O(L/M)\), hence \(O(1)\) for all \(d\ge1\). Each cloud particle is separated from the first by at least \(L/5\) for large \(L\), and all cells lie in the box.

\paragraph{Cloud cost.}
The chain rule along tangent pair increments gives, componentwise,
\begin{align}
 D_{1,j+1}&=\nabla_y-V_j\cdot\nabla_u,&
 D_{j+1,k+1}&=(V_j-V_k)\cdot\nabla_u .\label{eq:derivs}
\end{align}
In the second expression the fast coordinate \(y\) cancels exactly. Cloud row norms are at most one. Lemma~\ref{lem:cloud} bounds the squared norm of each cloud-only polynomial applied to \(\Phi\) by a constant. For the quadratic part one can also compute the directional cost exactly as \(\|\eta'\|^2\|V_j-V_k\|^2=2\|\eta'\|^2\) per Cartesian component. To sum the coefficients, anchor one cloud site in the subset. For \(p\) sites, \(2\le p\le r\), with largest center distance from the anchor in \([k,k+1)\), at least one other site belongs to that shell and the other \(p-2\) lie in its ball. Disjoint balls of fixed radius around the sites give \(O((1+k)^{d-1})\) sites in the shell and \(O((1+k)^d)\) in the ball. Thus there are \(O((1+k)^{d(p-1)-1})\) choices. The coefficient is bounded by \(A((k-C_0)_+)\) throughout the support. Monotonicity and \eqref{eq:packing} bound the weighted sum per anchor. The total cost, including \eqref{eq:quadratic}, is \(O(N)\).

\begin{proof}[Proof of Theorem~\ref{thm:one}]
Divide the fixed \(y\)-cube into \(m^d\) congruent cubes. Use a translated scaled copy of one smooth, normalized packet supported strictly inside each. Its \(k\)-th derivatives have norms at most \(C_km^k\). Take products with \(\Phi\) in \eqref{eq:onecoords}. Their supports, including their derivative supports, are disjoint for different small cubes. The packets therefore give an orthonormal family, and bounds on the diagonal form evaluations hold throughout their span. Compact support in the interior matters at order \(s>1\): extending a Dirichlet sine by zero does not generally preserve two square-integrable derivatives.

Call a subset \(I\) crossing if it meets both the isolated particle and the cloud. On the chosen support every such subset has diameter at least \(cL\), even if a particular monomial in \(P_{I,\nu}\) does not differentiate the isolated particle. The cut is weak in the following precise sense: the sum of the support suprema of its coefficients, including the pair weights, is at most \(C N^{r-1} A(cL)\). Indeed there are at most \(\sum_{p=2}^r\binom{N-1}{p-1}\) crossing subsets, each with boundedly many terms. Using \eqref{eq:derivs} and Lemma~\ref{lem:cloud} to expand the fixed polynomials gives a squared derivative cost at most \(C(1+m^{2s})\) per subset. Thus on the unit sphere of the span
\begin{equation}\label{eq:oneenergy}
 \cQ_N[\psi]\le C_1N+C N^{r-1}A(cL)(1+m^{2s}).
\end{equation}
The potential bound on the support is included in \(C_1 N\). There are no derivatives of \(a_{I,\nu}\) in this form estimate. Choose \(m=\lfloor c_0[N^{r-1}A(cL)]^{-1/(2s)}\rfloor\). For sufficiently small \(N^{r-1}A(cL)\), the floor is at least half its argument and the second term in \eqref{eq:oneenergy} is bounded independently of \(N\).

It remains to impose statistics. If \(T_\pi\) permutes particle coordinates and \(\chi_\pm\) is the trivial or sign character, then
\[
 \psi\longmapsto (N!)^{-1/2}\sum_{\pi\in S_N}\chi_\pm(\pi)T_\pi\psi
\]
is an isometry of this localized space. Distinct permutation images occupy disjoint assigned cells even after taking derivatives. Form invariance makes this map preserve form energies as well as inner products. Thus each symmetry sector has an \(m^d\)-dimensional space of energy at most \(C_1N+C_2\). The min--max principle gives \eqref{eq:count}. Each counted state contributes at least \(e^{-\beta(C_1N+C_2)}\) to the finite trace, giving \eqref{eq:one}. For \(\alpha>d\), \(L^\alpha/N\to\infty\).
\end{proof}

For only the pair term \((r,s)=(2,1)\), exciting just the first coordinate of \(I_L\) also works. A span of the first \(m\) Dirichlet sine functions there, times the ground modes in the other directions, obeys the first-derivative bound \(C(m^2+d)\) throughout the span. Thus already one soft direction supplies \(\frac12 h(cL)-\frac12\log N-O(1)\) log states. Using all \(d\) directions gives \eqref{eq:count}.

For a general summable envelope it suffices that \(h(R)/R^d\) be unbounded along a sequence to exclude a finite limiting free energy per particle. Choose \(N=\lceil\rho(R/c)^d\rceil\) on that sequence, using monotonicity of \(h\). In particular \(A(R)\le C\exp[-\kappa R^d(\log R)^\gamma]\) with \(\gamma>0\) gives super-volume growth. This does not settle the bare marginal tail \(\exp(-\kappa R^d)\). Unboundedness of \(h(R)/R^d\) along a sequence does not itself guarantee \eqref{eq:packing}, because a monotone envelope can have long plateaus.

\section{Many simultaneous cuts with a weak kinetic floor}\label{sec:floor}
Add the ordinary kinetic form
\begin{equation}\label{eq:ordinary}
 \cQ_{N,\eps}^{\full}[\psi]=\cQ_N[\psi]+\tfrac{\eps}{2}\|\nabla_x\psi\|^2,
 \qquad 0<\eps<1 .
\end{equation}
Write \(Z_\pm^{\full}(\beta;N,L,\eps)\) for the corresponding heat trace of \(N\) particles in the full box of side \(L\). The added kinetic operator does not commute with \(D\), so restriction of \eqref{eq:ordinary} to a sharp dipole would define a different problem. At any fixed \(\eps>0\) the full Dirichlet trace is finite by ordinary ellipticity and stability.

\begin{thm}[Simultaneous-cell lower bound]\label{thm:floor}
Assume \(A(R)\le C\exp(-\kappa R^\alpha)\) for large \(R\), with \(\alpha>d\), and the stability, packing and tiled-support conditions of Section~\ref{sec:model}. Fix \(\rho\) and \(\beta>0\), and put \(t=\log(1/\eps)\). For every sufficiently small \(\eps\) there is an integer \(n\) and a cell size \(R=(n/\rho)^{1/d}\asymp t^{1/\alpha}\), both fixed as \(q\) grows, such that in either symmetry sector
\begin{equation}\label{eq:tileresult}
 \liminf_{q\to\infty}
 \frac{\log Z_\pm^{\full}(\beta;n q^d,qR,\eps)}{(qR)^d}
 \ \ge\ c_1t^{1-d/\alpha}-C_\beta .
\end{equation}
The constants do not depend on \(\eps\) or \(q\). This is a thermodynamic lower bound on the specified tiled cubes. If the conventional fixed-density limit exists, it obeys the same bound.
\end{thm}

For our fixed-width single cut, keeping the added packet energy bounded requires a packet scale \(m=O(\eps^{-1/2})\). Its resulting logarithmic count is only \(O(t)\), independent of the total volume. This is a limitation of the single-cut estimate, not an upper bound on the spectrum. The proof below constructs a positive density \(R^{-d}\) of cuts while controlling \emph{all} interactions across cell boundaries.

\paragraph{Independent coordinates, not independent Hamiltonians.}
Divide the full cube of side \(qR\) into \(J=q^d\) macrocells of side \(R\). Put \(n=M+1\) particles in each. Inside cell \(b\), use offset sites \(a_j\) as before with \(L\) replaced by \(R\). Allow its center \(z_b\) to vary in a small fixed cube about its geometric center \(z_b^0\). Use a fixed-size \(y_b\)-cube centered near \(-3Re_1/8\). The coordinates are
\begin{equation}\label{eq:tilecoords}
 x_{b0}=z_b+y_b,\qquad
 x_{bj}=z_b+a_j+(Vu_b)_j-y_b/M,\quad j=1,\ldots,M .
\end{equation}
There are \(d[1+(M-1)+1]=dn\) coordinates per cell. For one component the column in \(y\) is \((1,-1/M,\ldots,-1/M)^T\), the \(u\)-columns are the columns of \(V\) padded by a zero, and the \(z\)-column consists of ones. They are mutually orthogonal across blocks. Their Gram matrix and corresponding inverse metric are
\begin{equation}\label{eq:gram}
 B^T B=\operatorname{diag}(n/M,I_{M-1},n),\qquad
 (B^TB)^{-1}=\operatorname{diag}(M/n,I_{M-1},1/n).
\end{equation}
Thus the integral of \(|\nabla_x\psi|^2\), with the constant Jacobian absorbed, is the sum over cells of
\[
 (M/n)\|\nabla_{y_b}\psi\|^2+\|\nabla_{u_b}\psi\|^2
       +(1/n)\|\nabla_{z_b}\psi\|^2 .
\]
The \(z_b\)-terms cost little but cannot be discarded by fixing local centers to points of zero full-dimensional measure.

Choose normalized fixed-width smooth product packets in \(u_b\) and \(z_b\). Take widths small enough to preserve the disjoint physical particle cells. In each \(y_b\)-cube choose one of the \(m^d\) disjoint smooth subcube packets used before. Products give an orthonormal space of dimension \(m^{dJ}\); a change of any packet label gives disjoint supports. The floor in \eqref{eq:ordinary} therefore costs at most \(C\eps(J m^2+N)\) on its whole unit sphere. This accounts for the \(dJ(M-1)\) internal cloud degrees of freedom.

\paragraph{Intercell interactions.}
Within one cloud the local derivative identity \eqref{eq:derivs} is unchanged because pair differences eliminate \(\nabla_{z_b}\). The total coefficient-weighted cloud cost is \(O(Jn)\) by the packing estimate. Every other same-cell term touches the isolated particle and has diameter at least \(R/5\). In different macrocells let \(k\ge1\) be the largest distance, in the max norm on \(\mathbb Z^d\), of an occupied cell index from a chosen anchor cell index. Every particle lies within \(3R/8+O(1)\) of its cell center in the max norm, uniformly in \(R,J\). A pair in the anchor and the far cell therefore has Euclidean separation at least \(Rk-3R/4-O(1)\ge c_*Rk\) for a fixed \(c_*>0\) and all large \(R\). This applies even if both particles belong to clouds.

For \(p\le r\) occupied particle positions, counting ordered \((p-1)\)-tuples of cell indices in the integer ball of radius \(k\), minus those in the ball of radius \(k-1\), bounds the number at radius \(k\) by \(C(1+k)^{d(p-1)-1}\). Multiplying by \(J n^p\) allows the anchor cell and all particle choices, overcounting harmlessly. For large \(R\),
\begin{equation}\label{eq:shell}
 \sum_{k\ge1}(1+k)^{d(r-1)-1}e^{-\kappa(c_* R k)^\alpha}
 \le C e^{-bR^\alpha}.
\end{equation}
For example, split the exponential exponent in two and bound one half at \(k=1\) and the other at a fixed lower bound for \(R\). Decrease \(b>0\) if necessary to cover the isolated/cloud terms in the same cell.

In a single packet product each component of a physical derivative is a linear combination of derivatives in \((y,u,z)\). More explicitly \(B^{-1}=(B^TB)^{-1}B^T\) per cell, so its operator norm is at most one. A difference between two particle derivatives uses at most two \(y\)-directions and two \(z\)-directions, with bounded coefficients, and its \(u\)-coefficients have bounded Euclidean norm. Alternatively rescale each fast \(y\)-packet to fixed width in its own subcube: the directional coefficient norm is now at most \(Cm\). Applying Lemma~\ref{lem:cloud} on the product of fixed packets after rescaling (the finitely many fixed packet shapes need only uniform moment bounds) gives squared cost at most \(C(1+m^{2s})\) for every polynomial in \eqref{eq:form}. In particular a polynomial that involves several fast coordinates still has total degree at most \(s\), not \(s\) per coordinate. Two different packet labels differ in at least one cell. Their compact supports there are disjoint and stay so after any of the local differentiations. Hence no off-diagonal form term is missed on passing to arbitrary superpositions. Combining this calculation with \eqref{eq:shell} and the tiled potential assumption gives
\begin{equation}\label{eq:tileenergy}
 \sup_{\psi\in\mathcal T,\,\|\psi\|=1}\cQ_{N,\eps}^{\full}[\psi]
 \le C N+C J n^r e^{-bR^\alpha}(1+m^{2s})
        +C\eps(Jm^2+N)
\end{equation}
where \(\mathcal T\) is the trial space just constructed. No intercell coupling was set to zero.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:floor}]
Take \(m=\lfloor c_2\eps^{-1/2}\rfloor\). Fix \(D_0\) such that \(bD_0^\alpha>s+1\), and set \(n=\lceil\rho D_0^d t^{d/\alpha}\rceil\), \(R=(n/\rho)^{1/d}\). Then \(n^r=O(t^{dr/\alpha})\), while \(m^{2s}=O(e^{st})\). Each error term in \eqref{eq:tileenergy} is \(O(N)\), uniformly for small \(\eps\). The disjoint physical cells again make the normalized symmetrization and antisymmetrization isometries on the entire space. By min--max and \(N=Jn\),
\[
 \frac{\log Z_\pm^\full}{JR^d}
 \ge \frac{d\log m}{R^d}-\beta C\rho .
\]
Since \(d\log m\ge dt/2-O(1)\) and \(R^d\asymp t^{d/\alpha}\), this proves \eqref{eq:tileresult}, uniformly before taking its indicated lower limit.
\end{proof}

\paragraph{What finite floor restores.}
For each \(\eps>0\), the full Hamiltonian dominates \(\eps\sum_i(-\Delta_i)/2-BN\). Hence, by eigenvalue comparison in the symmetry sector, \(Z_\pm^\full\le e^{\beta BN}Z^{\mathrm{ideal}}_{B,N}\), with the ideal Bose trace also bounding the ideal Fermi trace. For \(0<z<1\) the grand-canonical product bounds its \(N\)-particle coefficient:
\begin{align}
 \log Z_\pm^\full
 &\le \beta BN -N\log z+
 \sum_{j\ge1}\frac{z^j}{j}\Tr e^{j\beta\eps\Delta_{\Lambda_L}/2},
 \label{eq:ideal}\\
 \frac{\log Z_\pm^\full}{L^d}
 &\le\beta B\rho-\rho\log z+
 (2\pi\beta\eps)^{-d/2}\sum_{j\ge1}\frac{z^j}{j^{1+d/2}} .
 \nonumber
\end{align}
Indeed in each direction the Dirichlet sine-mode sum is at most the integral from zero of its decreasing Gaussian. For small \(\eps\), choose \(z=\rho(2\pi\beta\eps)^{d/2}<1/2\). We obtain
\begin{equation}\label{eq:upper}
 L^{-d}\log Z_\pm^\full\le (d\rho/2)t+C_{\beta,\rho}.
\end{equation}
A fixed-packing packet with \(m=1\) has energy at most linear in volume on these tiled exhaustions. Thus at each fixed positive floor the specific log partition function is bounded above, and it is bounded below on these tiled exhaustions. Neither estimate establishes convergence. As the floor vanishes, \eqref{eq:tileresult} gives a divergent lower bound and \eqref{eq:upper} gives a larger upper bound. They are not a matching pair of exponents.

\paragraph{Other envelopes.}
The counting proof leading to \eqref{eq:tileenergy} also specifies which sum must be small. For \(R\) large one may use
\[
 A_{\mathrm{eff}}(R)=A(R/5)+
 \sum_{k\ge1}(1+k)^{d(r-1)-1} A(c_* Rk).
\]
If the admissible rounded \(R_\eps=(n/\rho)^{1/d}\) satisfies \(n^r A_{\mathrm{eff}}(R_\eps)\le C\eps^s\), then the same argument yields a tiled lower bound \(c\,t/R_\eps^d-C_\beta\). For \(A(v)\le C\exp[-\kappa v^d(\log v)^\gamma]\) at large \(v\), \(\gamma>0\), \(\log(c_*Rk)\ge\frac12\log R\) for large \(R\). Splitting the exponential as in \eqref{eq:shell} gives \(A_{\mathrm{eff}}(R)\le C e^{-b R^d(\log R)^\gamma}\). Choose \(R\) by rounding up a sufficiently large multiple of \([t/(\log t)^\gamma]^{1/d}\) at fixed density. Then \(\log R\sim(\log t)/d\), \(n^r\) is at most polynomial in \(t\), and the required inequality holds. The resulting lower bound is \(c(\log t)^\gamma-C_\beta\). This is a divergence in \(\log\log(1/\eps)\), with no conclusion about the unenhanced critical case.

\section{A dipole-preserving comparison}
On the fixed global dipole fiber consider the pair inertia \(K_N(v)=K(v)+\eps/N\) in \eqref{eq:quadratic}, leaving the remaining terms alone. This uniform Kac-scaled addition is nonlocal and \(N\)-dependent. The tangent-gradient identity in Lemma~\ref{lem:finite} gives the exact floor
\begin{equation}\label{eq:kac}
 \frac{\eps}{2N}\sum_{i<j}\|\Dij\psi\|^2
 =\frac{\eps}{2}\|\nabla_{\rel}\psi\|^2 .
\end{equation}
Let \(Z_{\pm,\mathrm K}^\rel\) denote the trace of this relative operator.

\begin{cor}\label{cor:kac}
With the corresponding relative tiled-support assumptions, the lower bound \eqref{eq:tileresult} holds for \(Z_{\pm,\mathrm K}^\rel\) in place of \(Z_\pm^\full\). The effective-envelope and logarithmically enhanced lower bounds hold as well.
\end{cor}
\begin{proof}
In \eqref{eq:tilecoords} the cell sum is \(n z_b\). The geometric centers satisfy \(\sum_b z_b^0=0\). For \(J\ge2\) choose the matrix \(W\) of Lemma~\ref{lem:cloud} on the \(J\) labels and set
\(z_b=z_b^0+(Wv)_b\), taking \(d(J-1)\) small fixed-width packet coordinates in \(v\); for \(J=1\) simply take \(z_1=0\). The row bound keeps each center localized, and \(\sum_i x_i=n\sum_b z_b=0\) identically. The remaining dimension is
\[
 dJ+dJ(M-1)+d(J-1)=d(N-1).
\]
The relative chart has full fiber dimension. Its \(v\)-metric is \(n W^TW=nI\), orthogonal to all \(y,u\) columns. Thus \eqref{eq:kac} costs at most \(C\eps(Jm^2+N)\). Internal pair derivatives act just as before. Projecting the center coefficients for any cross derivative onto the \(W\)-columns cannot increase their norm. The same fixed-order directional estimates and support separations give \eqref{eq:tileenergy} with the same orders. The \(m^{dJ}\) choices of fast packet remain independent. Symmetrizing on the relative fiber and using min--max proves the bounds.
\end{proof}
The equality of the relative gradient forms does not make the ordinary full Hamiltonian in \eqref{eq:ordinary} a sharp-\(D\) system. Nor is the Kac addition a spatially local correction satisfying the original fast envelope.

\section{A classical comparison and finite moment data}\label{sec:classical}
The quantum proof does not integrate the momenta at fixed position. In the classical quadratic model this integration \emph{is} exact. If \(\mathsf L(x)\) is the weighted graph Laplacian with weights \(K_{ij}=K(|x_i-x_j|)\), the momentum integral on the plane of zero total momentum gives \((2\pi/\beta)^{d(N-1)/2}(\det{}'\mathsf L)^{-d/2}\) with induced Euclidean measure. The prime excludes the constant vector. The classical fixed-dipole position integral includes the usual \(1/N!\). Using delta functions instead of induced measures changes at most powers of \(N\) here. The determinant description and matrix-tree methods in this problem predate the following comparison \cite{classical}.

\begin{prop}[Classical cut bound]\label{prop:classical}
For \eqref{eq:quadratic} with \(U_N\) as in the single-cloud construction, if \(K(R)\le C e^{-\kappa R^\alpha}\), the classical relative partition function on the box satisfies
\[
 \log Z_{\rm cl}\ge c' L^\alpha-O_\beta(N\log N)
\]
at the chosen density. In particular \(\alpha>d\) precludes a finite classical limiting free energy per particle.
\end{prop}
\begin{proof}
Test the Rayleigh quotient of \(\mathsf L\) on the vector with first entry \(1\) and all other entries \(-1/M\). Its sum is zero and its squared norm is \(N/M\). On the region \eqref{eq:onecoords} all cloud edges drop out, giving
\[
 \lambda_2(\mathsf L)\le (N/M)\sum_{j=2}^N K_{1j}
 \le CN e^{-\kappa(cL)^\alpha}.
\]
The other eigenvalues are bounded by \(N\sup K\) by comparison with the complete graph of constant weight. Therefore \(\log\det{}'\mathsf L\le-\kappa(cL)^\alpha+O(N\log N)\). Integrate over the whole product of fixed-width \(y,u\) intervals used for localization, without a trial wave function. Its relative volume is bounded below by \(e^{-C N}\): the coordinate Gram matrix is \(\operatorname{diag}(N/M,I)\) per component and each interval has size bounded below. The Boltzmann cost of the potential is at most \(\beta uN\) in the negative logarithm. The Gaussian factors cost at most \(O_\beta(N)\) and \(\log N!=O(N\log N)\), which proves the estimate.
\end{proof}

\begin{prop}[A finite-jet contrast in one dimension]\label{prop:twins}
For every integer \(m\ge0\) there are smooth even strictly positive kernels \(K_e,K_g\) with equal moments of orders \(0,2,\ldots,2m\). The first has a two-sided exponential sandwich, the second a Gaussian upper tail. For zero potential the one-dimensional \emph{classical} model on a line with the periodic distance convention of \cite{classical} has bounded \(F/N\) for the former and \(F/N\to-\infty\) for the latter.
\end{prop}
\begin{proof}
Take \(K_e(r)=e^{-\sqrt{1+r^2}}\), bounded above and below by positive multiples of \(e^{-|r|}\). On \(r\ge0\), form
\(K_0(r)=K_e(r)e^{-g(r-R)}\) with \(g(v)=v^2e^{-1/v^2}\) for \(v>0\), zero otherwise. Its even extension is smooth and has a Gaussian upper bound at infinity. Choose smooth nonnegative bumps \(b_0,\ldots,b_m\) supported in disjoint small neighborhoods of distinct positive points in a fixed bounded interval. Normalize their integrals to one. As the neighborhoods shrink the matrix \(T_{jk}=\int_0^\infty r^{2j}b_k(r)\,\dd r\) approaches the Vandermonde matrix in the squares of those points. Fix supports for which \(T\) is invertible. With
\[
 d_j(R)=\int_0^\infty r^{2j}(K_e-K_0)(r)\,\dd r,\qquad
 c(R)=T^{-1}d(R),
\]
set \(K_g=K_0+\sum_k c_k b_k\) on the half-line and extend evenly. Dominated convergence implies \(d_j(R)\to0\). On the fixed bump supports \(K_0=K_e\) for large \(R\) and has a positive lower bound, so the correction preserves positivity. This gives exact equality of the stated moments, or equivalently of the Fourier Taylor coefficients through degree \(2m\).

For \(K_e\) use the boundedness result of \cite[Sec.~III.1]{classical}. For \(K_g\), use ring coordinates \(v_j=(x_{j+1}-x_1)\bmod L\) in \((0,L)\), removing the common translation. On the region \eqref{eq:onecoords}, \(v_j=a_j+(Vu)_j-(N/M)y\) lies between \(L/4-O(1)\) and \(L/2+O(1)\). Both \(v_j\) and \(L-v_j\) are at least \(L/5\) for large \(L\), so taking the shorter ring distance preserves the cut bound. There is no wrap in the coordinate lifts. The map \((y,u)\mapsto(v_j)_{j=1}^M\) is one-to-one, with absolute Jacobian \(N/\sqrt M\): the \(y\)-column is \(-(N/M)\mathbf1\), perpendicular to the orthonormal \(V\)-columns. Thus the integration region still has volume at least \(e^{-CN}\) in the translation-fixed measure of \cite[Eqs.~(28)--(29)]{classical}. Proposition~\ref{prop:classical}'s determinant estimate applies there. The Gaussian gives a term proportional to \(L^2\), which beats \(N\log N\).
\end{proof}
Only finitely many moments are matched. In particular the comparison does not imply a quantum exponential-tail upper bound for \(K_e\), which would require an upper estimate on a variable-coefficient \emph{quantum} heat trace.

\section{Computational controls}\label{sec:numeric}
Four controls test distinct steps of the argument. None computes a many-body thermodynamic limit or provides interval-certified errors.

\paragraph{Classical pointwise graph weight.}
On a line at \(\rho=1\), compare unit-spaced positions with a central evenly spaced cloud on \([-L/8,L/8]\), compensated as in \eqref{eq:onecoords}, and the isolated particle at \(-3L/8\). The diagnostic is \(\tfrac12(\log\det{}'\mathsf L_{\rm uniform}-\log\det{}'\mathsf L_{\rm isolated})\), a difference of log momentum weights at two individual configurations. For \(K(r)=e^{-r^\alpha}\), the small isolated edge can vanish in ordinary floating-point determinant subtraction. To keep it, delete the isolated row and column and write the cofactor in the orthonormal decomposition of the cloud into its constant vector and its complement. Factor the largest isolated weight from the scalar Schur complement \emph{in log coordinates}, then add \(\log N\) to obtain the pseudodeterminant. Direct cofactors agree where the small factor is resolved. Figure~\ref{fig:graph} shows all 24 comparisons. The \(\alpha=1.5\) row remains negative even at \(N=256\); this finite-size sign does not determine an integrated free energy or a quantum spectrum.
\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/pointwise-weights.pdf}
\caption{Difference of classical log momentum weights evaluated at the two specified configurations, for $K(r)=e^{-r^\alpha}$ and $L=N$. Columns give particle number and rows give the tail exponent. Values are rounded to two decimals; signs also distinguish the cases without color. No position integration enters these numbers.}
\label{fig:graph}
\end{figure}
\paragraph{Moment matching.} For \(m=3\) and \(R=40\), the code uses bumps \(e^{-1/(1-z^2)}\) on \(|z|<1\), zero elsewhere, with \(z=(r-a)/0.13\) and centers \(a=0.25,0.75,1.25,1.75\). The numerical bound for the maximum relative correction on the compact core was below \(7.01\times10^{-7}\). Normalizing each bump only rescales its fitted coefficient. The existence proof in Proposition~\ref{prop:twins} does not depend on this check.

\paragraph{Supports and derivatives.}
For balanced clouds of sizes \(2\) through \(39\) and \(63,65,127,129,257\), the largest observed \(V^TV-I\) entry in absolute value was below \(4.1\times10^{-15}\) and the maximum row sum was below \(2.45\). For the normalized smooth packet proportional to \(\exp[-1/(1-4u^2)]\) on \(|u|<1/2\), the second, fourth and sixth momentum moments were \(12.3104,\ 1302.5271,\ 1.54025\times10^6\). The unit-width moments, rescaled for each actual packet width, test the derivative estimates through third order. In seven one-dimensional cell geometries with \(J\in\{1,2,4\}\), \(M\in\{8,16,32\}\) and \(R=M+1\), the inverse-coordinate and metric residuals were below \(9\times10^{-16}\). All assigned supports were disjoint, and all pairs other than within-cloud pairs had support separation at least \(R/5\). For \(J=2\), the log of the \emph{per-cell} summed Gaussian coefficient envelope on fast derivative directions was about \(-6.347,-20.497,-72.668\) at \(R=9,17,33\), respectively. These values subtract \(\log J\) from the log of the sum over all cells, including intercell pairs. They do not estimate the log partition function per volume: narrow packets can give large localization constants in \eqref{eq:tileenergy}.

\paragraph{A true two-body spectrum.}
For \(N=2\) in one dimension the relative separation \(v=x_1-x_2\) has \(D_{12}=2\partial_v\). With Gaussian inertia and an additive pair floor \(\delta\), the relative Hamiltonian is \(-2\partial_v[(e^{-v^2}+\delta)\partial_v]\). We use the full relative interval \((-R,R)\) with Dirichlet endpoints and set \(\beta=1\). Exchange sends \(v\) to \(-v\), so the trace reported here sums the even (bosonic) and odd (fermionic) sectors rather than representing either sector alone. On a mesh of \(n_g=1000,2000,4000\) interior sites, let \(h=2R/(n_g+1)\). Put \(a_{j+1/2}=2(e^{-v_{j+1/2}^2}+\delta)/h^2\) at edge midpoints. The tridiagonal matrix has diagonal \(a_{j-1/2}+a_{j+1/2}\) and off-diagonal \(-a_{j+1/2}\). Summing \(e^{-E}\) over its eigenvalues gives Table~\ref{tab:spectrum}. The pair floor \(\delta\) is not the full-space ordinary floor. The trace decreases as \(\delta\) rises, as required by form ordering; its growth with \(R\) at fixed \(N=2\) is not a fixed-density limit.

\begin{table}[htbp]\centering
\caption{Two-body relative heat trace at 4000 interior points. The final column is the relative change on refining from 2000 to 4000 sites at zero floor, not a certified continuum error.}\label{tab:spectrum}
\begin{tabular}{r r r r r}
\toprule
 \(R\)&\(\delta=0\)&\(\delta=10^{-4}\)&\(\delta=10^{-2}\)& Change at \(\delta=0\)\\
\midrule
 1 &0.0628701&0.0628367&0.0596253&\(1.05\times10^{-7}\)\\
 2 &1.43618&1.43480&1.32354&\(1.07\times10^{-6}\)\\
 3 &13.4607&12.1918&4.63335&\(5.27\times10^{-4}\)\\
\bottomrule
\end{tabular}\end{table}

\section{Scope of the obstruction}
The mechanism in Theorem~\ref{thm:one} combines two facts. A cloud can be localized at fixed packing cost per particle, and a weak cut then makes a \emph{polynomial} momentum penalty small across a large set of orthogonal states. The second fact depends on fixed order. In an auxiliary unit-size channel, a coefficient \(a\) multiplying \(p^{2s}\) permits momenta of order \(a^{-1/(2s)}\) below a fixed energy. For \(a(e^{p^2}-1)\) the corresponding scale is only of order \(\sqrt{\log(1/a)}\). This calculation explains a hypothesis, not an infinite-order many-body counterexample. An arbitrarily small slower-decaying positive interaction can likewise invalidate the common fast envelope. It does not on that account prove extensive quantum thermodynamics.

Neither lower bound identifies a typical equilibrium configuration. The scale \(R_\eps\) is chosen for a variational construction, not extracted from a measured correlation or hole-size distribution. No transition, relaxation law, ergodic property, dynamics, or universality among fracton theories follows. Gauge constraints, Hilbert-space projection, singular contact interactions, and confining potentials that violate the support bounds require their own comparison. A lattice spacing or hard momentum cutoff is not the positive kinetic floor of \eqref{eq:ordinary}; in particular strict momentum bandlimiting is incompatible with the compact position packets used here. Matching the floor asymptotic, proving a nontrivial quantum slow-tail upper bound with exact dipole conservation, and classifying the bare critical case remain open.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. OpenAI Astra 6.2 assisted with the mathematical work, manuscript preparation and verification of the supplied computations. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}